\documentclass[11pt,letterpaper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.72in,centering,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Extending partial automorphisms of tournaments},
  pdfsubject={The extension property for partial automorphisms of finite tournaments},
  pdfkeywords={tournaments, EPPA, profinite graphs, odd order, ample generics}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Comp}{\mathcal{C}}
\newcommand{\Pairs}[1]{#1^{[2]}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\Adj}{\operatorname{Adj}}
\newcommand{\res}{\mathord{\upharpoonright}}
\author{Ruijun Wang}
\title{Extending partial automorphisms of tournaments}

\begin{document}
\begin{abstract}
We prove that the class of finite tournaments has extension property for partial automorphisms, also known as, Hrushovski property. This answers a question of Herwig and Lascar.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A \emph{tournament} is a set with an irreflexive relation $\to$ such that
for distinct $x,y$ exactly one of $x\to y$ and $y\to x$ holds. A
\emph{partial automorphism} of a tournament $A$ is an isomorphism
$p\colon D\to E$ between the induced tournaments on two subsets of $A$.
The subsets may overlap.

\begin{theorem}\label{thm:main}
For every finite tournament $A$ there is a finite tournament $B$
containing $A$ as an induced subtournament such that every partial
automorphism of $A$ extends to an automorphism of $B$.
\end{theorem}

The same $B$ works for all the partial automorphisms of $A$. This is the
\emph{extension property for partial automorphisms} (EPPA), also called
the Hrushovski property after its proof for finite graphs \cite{Hr}.
Theorem~\ref{thm:main} answers the question of Herwig and Lascar
\cite[Section~6]{HL}, restated as Problem~1.1 in \cite{EG}.

The difficulty already appears in the action on pairs. Every finite
tournament has automorphism group of odd order. Indeed, a nonidentity
involution would interchange two vertices and reverse their edge, so
Cauchy's theorem applies. Every product of the chosen extensions and
their inverses must therefore avoid interchanging two points.
Conversely, every action of a finite
group of odd order on a finite set admits an invariant tournament. Each
orbit of ordered pairs of distinct points is disjoint from its reverse,
so we may choose one orbit from each pair of opposite orbits.

For our purpose it suffices to find such an action on a set with distinct
points $w_x$ indexed by $x\in A$, realizing each partial automorphism
$p$ by an element carrying $w_x$ to $w_{p(x)}$ throughout $\dom p$.
Indeed, any directed edge of $A$ maps to any other by a partial
automorphism. Hence all the prescribed arrows between the $w_x$ lie in
one orbit, which we can orient as required.

\subsection*{Background}
Herwig and Lascar \cite{HL} related the tournament problem to the pro-odd
topology on free groups. Huang, Pawliuk, Sabok and Wise \cite{HPSW}
proved, in particular, the extension result for families with pairwise
disjoint domains and pairwise disjoint ranges. Hubi\v{c}ka, Jahel,
Kone\v{c}n\'y and Sabok \cite{HJKS} established EPPA for multipartite and
semigeneric tournaments. In those classes an extension may have
nonadjacent vertices. Etedadialiabadi and Gao \cite{EG} formulated the
problem in terms of extending partial permutations to permutations
generating a group of odd order. Corollaries~\ref{cor:odd} and~\ref{cor:oddclosed}
give the group-theoretic consequences. Corollary~\ref{cor:ample} gives
ample generics via the connection established by Siniora \cite{Siniora}.

\subsection*{Plan of the proof}
We construct a compact group $P$ topologically generated by elements
$s_i$, one for each partial automorphism $p_i$ of $A$. Our first goal
is a continuous finite coloring of the pairs $(g,x)\in P\times A$ with
\begin{equation}\label{eq:target}
 c(g,x)=c(gs_i,p_i(x))\quad(x\in\dom p_i),\qquad
 x\longmapsto c(g,x)\ \text{injective for each }g .
\end{equation}
Continuity ensures that only a finite quotient of $P$ is needed.
The functions $g\mapsto c(g,x)$ then provide the points $w_x$.

View the equalities in \eqref{eq:target} as edges above the base edges
$g\to gs_i$. Our lifting theorem reduces separation in a fiber to a
condition on \emph{pairs} of lifts. To exploit it, we replace single
vertices of $A$ by $k$-element subsets. Two distinct such subsets have a
larger union. Descending induction therefore lets us determine the union
first, and the odd order of its automorphism group lets us recover the
two subsets. Sections~\ref{sec:compact} and~\ref{sec:apply} give this
reduction and the proof of Theorem~\ref{thm:main} assuming the lifting
theorem.

The obstacle in proving the lifting theorem is a dependence between two
finite choices. In a minimal counterexample, deleting any nonempty open
set of edges permits a separating coloring. Restoring those edges will
require a sequence of moves whose length depends on the number of colors.
The location and size of the deletion, in turn, depend on the length
of the sequence. The interpolation argument in Section~\ref{sec:bound}
breaks this dependence by bounding the palette uniformly over all
deletions.

Sections~\ref{sec:minimal} and~\ref{sec:levels} provide three disjoint
sets of base edges. We delete one lift over a part of the first set.
Over the other two sets we arrange a sequence of changes of level,
one lift at a time. In Section~\ref{sec:restore} we use these levels to
assign a permutation to each base edge. Correcting by a potential then
restores the equalities on the deleted edges while keeping two vertices
in a common fiber distinct.
\subsection*{AI declaration}
AI model is gpt 6, 6.2 and 6.3. The proof of main theorem is formalizated in Lean and available on \href{https://github.com/RayjunWang/EPPAtournaments}{github}.
\section{Compact graphs and the lifting theorem}\label{sec:compact}

\subsection{Graphs and components}
A graph $X$ will have compact zero-dimensional Hausdorff spaces $V(X)$
and $E(X)$ of vertices and edges, with continuous endpoint maps
$e\mapsto e^-,e^+$. We regard $e$ as directed from $e^-$ to $e^+$.
A graph map is continuous on both spaces and respects endpoints. A
subgraph is closed on both spaces and includes the ends of its edges.
Deleting an open set of edges leaves all vertices in place.

Zero-dimensional means that there is a base of clopen sets. We recall
three useful facts. First, an open cover of a compact space of this kind
admits a finite disjoint clopen refinement. Take a subordinate finite
clopen cover and subtract the preceding sets from each successive set.
Second, a continuous map from a closed subset into a nonempty finite
discrete space extends to the whole space. The finitely many closed
fibers can be put in disjoint clopen neighborhoods. Third, a continuous
function on a compact space constant on the fibers of a continuous map
to a Hausdorff space descends continuously to the image, since the map
onto its image is a quotient map.

We will also use the following selection argument. Suppose a choice
from a finite set is to be made at each base edge, subject to a condition
on \emph{all} its lifts. If, for each fixed choice, the set of lifts
violating the condition is closed, then the base edges where that choice
fails form a compact set. Thus whenever a choice exists at every edge,
we can choose continuously, by taking a disjoint clopen refinement of
the open cover of admissible choices.

A \emph{coloring} of $X$ is a continuous map from $V(X)$ to a finite
discrete set. It is \emph{flat} if it has equal values at the ends of
each edge. We call $X$ \emph{connected} if it has a vertex and every
flat coloring is constant. This is connectedness in the sense of
profinite graphs. It can be tested with just two colors.

We record all flat colorings in a single map
\[
        \kappa_X\colon V(X)\longrightarrow \Comp(X),\qquad
        x\longmapsto (c(x))_c .
\]
Here $c$ ranges over all flat colorings with palettes $\{1,\ldots,n\}$
for $n\geq 1$, and $\Comp(X)$ is the image in the product. The space $\Comp(X)$ is compact
Hausdorff and zero-dimensional. Give an edge the common $\kappa_X$-value
of its endpoints. A \emph{component} consists of all vertices and edges
with a given value. In particular we do not assume that two vertices in
one component can be joined by a finite path.

\begin{lemma}\label{lem:components}
Every component is connected. The image of a connected graph under a
graph map is connected and lies in a single component of the target.
The intersection of a nonempty chain of connected subgraphs ordered by
inclusion is connected.
\end{lemma}

\begin{proof}
Extend a flat coloring of the component indexed by $u$ continuously to
all vertices. The edges on which the extension fails to be flat form a
compact set, whose image in $\Comp(X)$ misses $u$. Choose a clopen
neighborhood of $u$ disjoint from this image. Use the extension above
that neighborhood and a constant elsewhere. The resulting coloring is
flat on $X$, so by the definition of $\kappa_X$ its restriction to the
component is constant.

The image assertions follow by pulling back flat colorings. For a
chain, compactness gives a vertex in the intersection. Extend a flat
coloring of the intersection to the ambient vertices. If every member
of the chain contained a violating edge, compactness would give such
an edge in the intersection. The extension is therefore flat, hence
constant, on some member of the chain.
\end{proof}

\subsection{Potentials}
We say that $T$ has the \emph{potential property} if for every finite
group $H$ of odd order and every continuous $a\colon E(T)\to H$ there
is a continuous $b\colon V(T)\to H$ such that
\begin{equation}\label{eq:potential}
                 b(e^+)=a(e)b(e^-)\qquad(e\in E(T)).
\end{equation}
For an additive group this reads $b(e^+)-b(e^-)=a(e)$. The property
passes to every subgraph, by extending the edge assignment.

Here is the intersection property of tree-like profinite graphs that we
will use. For the general theory see \cite{Au,AS}. The short argument
below needs only potentials with values in $\F_3$.

\begin{lemma}\label{lem:intersect}
If $R$ and $S$ are connected subgraphs of a graph with the potential
property and have a common vertex, then $R\cap S$ is connected.
\end{lemma}

\begin{proof}
Extend any flat $\F_3$-coloring of $R\cap S$ to a continuous function
$f$ on $V(R)$. On $E(R)$ take the increments $f(e^+)-f(e^-)$ and on
$E(S)$ take zero. The two prescriptions agree on $E(R)\cap E(S)$, so
they give a continuous assignment on the union. Its potential $b$ is
constant on $S$, and $b-f$ is constant on $R$. Thus $f$ is constant on
the intersection, as required.
\end{proof}

\subsection{The base graph}
Fix a finite set $I$. Form the product of one copy of $G$ for each
finite group $G$ of odd order equipped with a tuple $(g_i)_{i\in I}$.
It suffices to use all group laws on the sets $\{1,\ldots,d\}$ with
$d$ odd. In this product let $s_i$ have value $g_i$ at the indicated
coordinate. Let $P$ be the closure of the subgroup generated by the
$s_i$, with the product topology from the finite discrete groups.

The group $P$ is compact, Hausdorff and zero-dimensional. Every tuple
$(h_i)_{i\in I}$ in a finite group $H$ of odd order is the image of
$(s_i)_{i\in I}$ under a continuous homomorphism $P\to H$, by restriction
of a coordinate projection and relabeling. Every continuous map from $P$
to a finite discrete set factors through a surjective homomorphism
$\rho\colon P\to Q$ to a finite group of odd order. Indeed, cover $P$
by basic open sets on which the map is constant. A finite subcover uses
only finitely many coordinates, and we may take $Q$ to be the image of
$P$ in their product.

Let $T$ be the graph with $V(T)=P$, $E(T)=P\times I$ and
\[
                 (g,i)\colon g\longrightarrow gs_i .
\]

\begin{lemma}\label{lem:base}
The graph $T$ has the potential property.
\end{lemma}

\begin{proof}
For a continuous assignment $a\colon P\times I\to H$ with $|H|$ odd,
factor the tuple of functions $a(\,\cdot\,,i)$ through one finite
quotient $\rho\colon P\to Q$ as above. Write $q_i=\rho(s_i)$ and
$a(g,i)=\bar a(\rho(g),i)$. On $Q\times H$ consider the permutations
\[
           (u,h)\longmapsto (u q,d(u)h)
            \qquad (q\in Q,\ d\colon Q\to H).
\]
In this paragraph we write the action on the right, with products
acting in the order written. The permutations form a group $W$ of
order $|Q|\,|H|^{|Q|}$, and $W\to Q$ sending the displayed permutation
to $q$ is a homomorphism. Define $t_i\in W$ by
\[
             (u,h)\cdot t_i=(u q_i,\bar a(u,i)h).
\]
Choose a continuous homomorphism $\eta\colon P\to W$ sending $s_i$ to
$t_i$. Its composite with $W\to Q$ agrees with $\rho$ on the generators
and hence on $P$ by density. We can therefore define $b$ by
\[
                    (1,1)\cdot\eta(g)=(\rho(g),b(g)).
\]
This is continuous, and acting next by $t_i$ gives
$b(gs_i)=\bar a(\rho(g),i)b(g)=a(g,i)b(g)$.
\end{proof}

\subsection{The lifting theorem}
For a graph map $\pi\colon L\to T$, call the vertices or edges over
one vertex or edge its \emph{lifts}. We impose the following two
conditions.
\begin{enumerate}
\item There is a continuous finite labeling of $V(L)$ which is
injective on each vertex fiber.
\item Each of the two endpoint maps is injective on each edge fiber.
\end{enumerate}
A \emph{separating coloring} is a labeling as in the first condition
which is also flat. In particular, the given labels need not be flat.

Label each edge by its initial vertex label. This distinguishes all
lifts of a fixed edge. The ordered pairs of distinct lifts of the same
vertex, and likewise of the same edge, form compact spaces, since the
inequality is detected by finite labels. They form the vertex and edge
spaces of a graph $\Pairs{L}$ with coordinatewise endpoints, by the
second condition. More explicitly,
\[
\begin{aligned}
 V(\Pairs{L})&=\{(x,y)\in V(L)^2:\pi(x)=\pi(y),\ x\neq y\},\\
 E(\Pairs{L})&=\{(d,f)\in E(L)^2:\pi(d)=\pi(f),\ d\neq f\}.
\end{aligned}
\]
The graph $\Pairs{L}$ maps to $T$ by the common projection.

\begin{theorem}[Lifting theorem]\label{thm:lift}
Suppose $T$ has the potential property and $\pi\colon L\to T$ satisfies
the two conditions above. If on each component of $\Pairs{L}$ the
projection to $T$ is injective on vertices, then $L$ admits a separating
coloring.
\end{theorem}

The hypothesis concerns one component at a time. Different components
may project to overlapping parts of $T$. We first show why the condition
on pairs is useful for tournaments.

\section{From subsets to a finite witness}\label{sec:apply}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:lift}]
For $|A|\leq 1$ we can take $B=A$, so put $n=|A|\geq 2$.
Index all partial automorphisms of $A$ by $(p_i)_{i\in I}$ and use the
group $P$ and graph $T$ constructed in Section~\ref{sec:compact}. For
$1\leq k\leq n$, let $L_k$ have vertex space $P\times\binom{A}{k}$.
Over the edge $(g,i)$ take one edge
\begin{equation}\label{eq:layers}
       (g,S)\longrightarrow (gs_i,p_i(S))
       \qquad\text{for each }S\in\binom{\dom p_i}{k}.
\end{equation}
These are compact graphs, with the evident product topologies. Label a
vertex by $S$. The projection to $T$ satisfies both conditions of the
lifting theorem, since every $p_i$ is injective.

\smallskip
\noindent\emph{Descending induction.}
We prove that $L_k$ has a separating coloring for every $k$. The
constant coloring works for $k=n$. Assume that the conclusion holds for
all sizes greater than $k$ and consider a component $R$ of
$\Pairs{L_k}$. Write a typical vertex of $R$ as $(g,S_1,S_2)$. The
integer $|S_1\cup S_2|$ is a flat coloring, so is constant on $R$, say
equal to $\ell$. Since $S_1\neq S_2$, we have $\ell>k$.

Taking unions gives a graph map $R\to L_\ell$ by \eqref{eq:layers}.
The image is connected, so the separating coloring of $L_\ell$ is
constant there. Consequently the image has at most one vertex over any
base vertex. It also has at most one edge over each base edge, by
injectivity at the initial endpoint. By compactness, projection
identifies this image homeomorphically on vertices and edges with the
image $T'$ of $R$ in $T$.

For $v\in V(T')$ let $U_v$ be the unique union over $v$. This is a
continuous subset label. The isomorphism type of the induced tournament
on $U_v$ is constant, since it is a flat coloring of $T'$. Choose
isomorphisms $h_v\colon U_v\to F$ to a fixed representative, using the
same choice whenever the subset label is the same. For $e=(g,i)$ in
$T'$ put
\[
           a(e)=h_{e^+}\circ(p_i\res U_{e^-})\circ h_{e^-}^{-1}
                    \in\Aut(F).
\]
This assignment is continuous and $\Aut(F)$ has odd order. By
Lemma~\ref{lem:base} and restriction to $T'$ there is a potential $b$
for $a$. Put $\widetilde h_v=b(v)^{-1}\circ h_v$. Equation
\eqref{eq:potential} gives
\[
            \widetilde h_{e^+}\circ(p_i\res U_{e^-})
                 =\widetilde h_{e^-}.
\]
Consequently the coloring
\[
       (g,S_1,S_2)\longmapsto
       (\widetilde h_g(S_1),\widetilde h_g(S_2))
\]
is flat on $R$ and hence constant. Over a fixed $g$ the bijection $\widetilde h_g$
now recovers the two sets separately. Hence $R$ projects injectively on
vertices. Theorem~\ref{thm:lift} gives the desired coloring of $L_k$.

\smallskip
\noindent\emph{The finite action.}
At $k=1$ write the coloring as $c(g,x)$, with palette $J$. It satisfies
\eqref{eq:target}. Factor the entire tuple $(c(g,x))_{x\in A}$ through
a finite quotient $\rho\colon P\to Q$ of odd order. This defines words
$w_x\in J^Q$ by $w_x(\rho(g))=c(g,x)$. They already have distinct
values at the identity. For $q_i=\rho(s_i)$, flatness gives
\[
                 w_x(u)=w_{p_i(x)}(u q_i)
                 \qquad (u\in Q,\ x\in\dom p_i).
\]
Under the left action $(q\cdot w)(u)=w(uq)$ of $Q$ on $J^Q$ this says
$q_i^{-1}\cdot w_x=w_{p_i(x)}$. As explained in
Section~\ref{sec:intro}, we orient the orbit containing the prescribed
arrows forward and choose one orbit from each remaining pair of
opposite orbits. This gives the required tournament on $J^Q$, with
$A$ identified with its image under $x\mapsto w_x$.
\end{proof}

\section{A uniform bound on the number of colors}\label{sec:bound}

We turn to the proof of Theorem~\ref{thm:lift}. The next lemma is
conditional on the existence of a separating coloring. Its point is
that the bound is independent of the graph and of the initial palette.

\begin{lemma}\label{lem:bound}
Let $\pi\colon L\to T$ satisfy the two conditions of
Section~\ref{sec:compact} and suppose $T$ admits potentials for
$\F_3$-valued increments. Assume that the vertex fibers have size at
most $m\geq 1$. If $L$ admits a separating coloring, then it admits one
with at most $B_m$ colors, where
\[
       B_m=3^{b_m},\qquad b_1=0,\qquad
       b_m=m(b_{m-1}+1)\quad(m\geq 2).
\]
\end{lemma}

\begin{proof}
We induct on $m$. A constant coloring works when $m=1$. For $m\geq 2$
take the least $k\geq 0$ for which there is a separating coloring with
at most $3^k$ colors. Suppose for a contradiction that
\[
                  k>mt,\qquad t=b_{m-1}+1.
\]
Write the colors as elements of the field $K=\F_{3^k}$, and denote this
coloring by $c$. Fix an $\F_3$-subspace $U\subset K$ of dimension $t$.
We will construct a continuous flat function $f\colon V(L)\to K$ such
that no fiber of size $m$ has all its values in one coset of $U$.
The coset coloring will let us apply induction with smaller fibers.

\smallskip
\noindent\emph{Prescribing values on full fibers.}
Let $\mathcal P$ be the vector space over $K$ of polynomials of degree
at most $m-2$, including zero. For each $m$-element set $S\subseteq K$
let $W_S\subseteq K^S$ be the image of $\mathcal P$ under evaluation
on $S$. It contains the constant vectors, and
\[
       \dim_{\F_3}(W_S+U^S)
          \leq k(m-1)+tm < km=\dim_{\F_3} K^S .
\]
For each such $S$ choose
\begin{equation}\label{eq:escape}
                    g_S\in K^S\setminus(W_S+U^S).
\end{equation}
Call a fiber of size $m$ \emph{full}. On each full fiber with color set
$S$ prescribe $g(x)=g_S(c(x))$. To check continuity, observe that the
set of base vertices with all colors in $S$ present is
\[
                   F_S=\bigcap_{a\in S}\pi(c^{-1}(a)).
\]
These sets are closed by compactness and disjoint for distinct $S$ by
the fiber bound. Our prescription is continuous on the finite union of
the closed sets $\pi^{-1}(F_S)$, so extends to a continuous
$g\colon V(L)\to K$.

\smallskip
\noindent\emph{Correcting the increments.}
For every $e\in E(T)$ choose a polynomial $P_e\in\mathcal P$ satisfying
\begin{equation}\label{eq:interp}
       P_e(c(d^-))=g(d^+)-g(d^-)
            \qquad\text{for every lift }d\text{ of }e .
\end{equation}
The source colors of the lifts are distinct. With at most $m-1$ lifts
we can interpolate at those colors. If there are $m$ lifts, they
exhaust both endpoint fibers and match vertices of the same color, so
both full fibers have the same color set. The prescription of $g$ then
makes every right hand side zero, and $P_e=0$ works. There cannot be
more than $m$ lifts.

For a fixed polynomial the violating lifts form a closed set. The
selection argument in Section~\ref{sec:compact} gives continuous choices
of $P_e$. Apply the potential property in each $\F_3$-coordinate of the
finite vector space $\mathcal P$. This gives a continuous assignment
$v\mapsto H_v\in\mathcal P$ satisfying $H_{e^+}-H_{e^-}=P_e$. Define
\[
                       f(x)=g(x)-H_{\pi(x)}(c(x)).
\]
As $c(d^-)=c(d^+)$, equation \eqref{eq:interp} makes $f$ flat. On a
full fiber its vector of values, indexed by the colors $S$, belongs to
$g_S+W_S$. If all the values were in one coset of $U$, this vector
would be in $W_S+U^S$, since $W_S$ contains the constants. This
contradicts \eqref{eq:escape}.

\smallskip
\noindent\emph{Reducing the palette.}
Each coset class of $f$ modulo $U$, with its induced edges, is a
subgraph with vertex fibers of size at most $m-1$. It inherits the
separating coloring $c$. Apply induction on each class and use disjoint
palettes for the different classes. The result is continuous and flat,
since these classes are clopen and no edge joins different classes.
The total number of colors is at most
\[
                 3^{k-t}B_{m-1}=3^{k-1},
\]
contradicting the minimality of $k$.
\end{proof}

\section{The geometry of a minimal collision}\label{sec:minimal}

Assume the hypotheses of Theorem~\ref{thm:lift}. Call two distinct
vertices over the same base vertex a \emph{collision} if they belong to
one component. A graph over $T$ satisfying our two conditions has a
separating coloring if and only if it has no collision. Indeed, in the
absence of collisions each ordered pair of distinct vertices in one
fiber is distinguished by some flat coloring. Each coloring
distinguishes an open set of such pairs. Compactness of the pair space
gives a finite subcover, and the product of the corresponding colorings
works. If there are no pairs, use a constant coloring.

Suppose that $L$ has no separating coloring. Choose an
inclusion-minimal connected subgraph $D$ containing two distinct
vertices over the same vertex. To see that this is possible, start with
a component containing a collision. In a descending chain of candidate
subgraphs the sets of ordered pairs witnessing a collision are nested
nonempty compact subsets of $V(\Pairs{L})$. Their intersection is
nonempty, and the intersection of the subgraphs is connected by
Lemma~\ref{lem:components}. Zorn's lemma now applies.

Put $C=\pi(D)$. Two consequences of minimality will be used repeatedly.
\begin{enumerate}
\item Every proper connected subgraph of $D$ maps isomorphically onto
its image in $C$. The map is injective on vertices by minimality, and
on edges by injectivity of the initial endpoint within edge fibers.
The inverse on the image is continuous by compactness.
\item Every proper subgraph of $D$ has a separating coloring. Indeed, its
components are proper connected subgraphs of $D$, so it has no collision.
\end{enumerate}

\begin{lemma}\label{lem:double}
Every vertex of $D$ and of $C$ is incident with an edge. Each edge of
$C$ has at least two lifts in $D$.
\end{lemma}

\begin{proof}
The connected graph $D$ has at least two vertices, so it has an edge.
The set of edge endpoints is compact. A vertex outside it would have a
clopen neighborhood disjoint from it, whose indicator would be a
nonconstant flat coloring. Projecting gives the assertion for $C$.

Suppose an edge has a unique lift. For each label the base edges with
a lift of that label form a closed set. Thus labels absent over our
edge stay absent on a clopen neighborhood $W$ in $E(C)$. Every edge in
$W$ has exactly one lift, since $D$ maps onto $C$.

Delete all lifts of $W$. In the remaining proper subgraph choose a flat
$\F_3$-coloring $f$ distinguishing two fixed vertices of $D$ over the
same vertex of $C$. Such a coloring is obtained by mapping a separating
palette to two elements of $\F_3$. On the deleted edges the increments
$f(d^+)-f(d^-)$ descend continuously to $W$, since projection there is
a continuous bijection from a compact space. Extend by zero to $E(C)$.
For a potential $b$ of these increments, $f-b\circ\pi$ is flat on all
of $D$ and still distinguishes the fixed vertices. This contradicts
connectedness.
\end{proof}

\begin{lemma}\label{lem:proper}
Two proper connected subgraphs cannot cover $D$. Moreover, if $R$ is a
proper connected subgraph of $D$, then $E(R)$ has empty interior in
$E(D)$.
\end{lemma}

\begin{proof}
In a cover by two such subgraphs, each would supply at most one lift
of each base edge. Lemma~\ref{lem:double} forces each to supply exactly
one, and the two lifts are distinct. At any base vertex take an
incident edge. Its two lifts have distinct corresponding endpoints.
Since each subgraph has at most one vertex above the chosen vertex, the
two subgraphs have disjoint vertex sets. They are closed and cover
$D$, so membership in one of them is a nonconstant flat coloring.

For the second assertion, suppose $E(R)$ contains a nonempty clopen
subset $J$ of $E(D)$. Delete $J$ to obtain $D'$. Every component of
$D'$ meets $R$ in a vertex. Otherwise we could separate its point in
$\Comp(D')$ from the compact image of $V(R)$ by a clopen set. The
indicator pulled back to $V(D)$ would still be flat when $J$ was
restored, since every edge of $J$ has both ends in $R$. It would
separate that component from $R$, contradicting connectedness of $D$.

At least one component of $D'$ has a vertex or edge outside $R$. If
there is only one, that component and $R$ give the prohibited cover.
If there are two or more, partition $\Comp(D')$ into two clopen sets
separating two such components. For each part take the union of its
components and adjoin $R$. The result is closed, and it is connected
since every component meets $R$. Each of the two resulting subgraphs
misses an element outside $R$ on the other side. This gives another
cover by two proper connected subgraphs.
\end{proof}

Say $x\sim y$ in $V(D)$ when some proper connected subgraph of $D$
contains both. This is an equivalence relation. Single vertices qualify,
and the union of two proper connected subgraphs meeting in a vertex is
connected and remains proper by Lemma~\ref{lem:proper}. In particular,
$\pi$ is injective on each equivalence class. The ends of every edge
are equivalent, since that edge with its endpoints is a proper
connected subgraph by Lemma~\ref{lem:double}. We will only use this
relation on vertices. We do not assume that its classes are closed.

\subsection*{Three sets of base edges}
We now use the hypothesis of the lifting theorem on pairs. A component
of $\Pairs{D}$ lies in a component of $\Pairs{L}$, so its projection to
$C$ is injective on vertices. Its image under the first coordinate map
$\Pairs{D}\to D$ is therefore a connected subgraph projecting injectively
on vertices to $C$. In particular this image is proper in $D$.

\begin{lemma}\label{lem:three}
There exist three disjoint nonempty clopen subsets $E_0,E_1,E_2$ of
$E(C)$, an integer $r\geq 2$ and continuous numberings
$d_1(e),\ldots,d_r(e)$ of all the lifts in $D$ of each
$e\in E_0\cup E_1\cup E_2$. Each numbered set of lifts is clopen in
$E(D)$. There is a symmetric flat coloring
$\theta\colon V(\Pairs{D})\to\F_3$ such that, for $e\in E_i$ and
$p\neq q$,
\begin{equation}\label{eq:theta}
  \theta(d_p(e)^-,d_q(e)^-)=\theta(d_p(e)^+,d_q(e)^+)=i .
\end{equation}
\end{lemma}

\begin{proof}
Let $r$ be the minimum number of lifts of an edge of $C$. At an edge
attaining this minimum, all absent labels stay absent in a clopen
neighborhood $W\subseteq E(C)$. All the other $r$ labels must occur
everywhere in $W$. For each such label the corresponding clopen set of
lifts maps homeomorphically onto $W$, giving a continuous numbering.

For $e\in W$ let $F(e)\subseteq\Comp(\Pairs{D})$ consist of the
components containing the ordered pairs of distinct lifts of $e$.
This is a finite nonempty set. Fix a component $K$ and let $R$ be its
first coordinate image in $D$. For each $p$ the set
\[
                \{e\in W:d_p(e)\in E(R)\}
\]
is closed with empty interior in $W$ by Lemma~\ref{lem:proper} and the
homeomorphism just established. If $K\in F(e)$, then $e$ belongs to
one of these $r$ sets. A finite union of closed sets with empty
interior still has empty interior. We may therefore choose
$e_0,e_1,e_2\in W$ successively so that the sets $F(e_i)$ are pairwise
disjoint, avoiding at each step the finitely many earlier components.

Put the sets $F(e_i)$ in pairwise disjoint clopen neighborhoods in
$\Comp(\Pairs{D})$. Reversing ordered pairs induces a homeomorphism of
this space, since it preserves the component relation and the component
map is a quotient map. Each $F(e_i)$ is invariant under reversal. By
intersecting each neighborhood with its reverse we can make the
neighborhoods invariant too. Give them values $0,1,2$, respectively,
and use $0$ on the complement. Pulling back gives a symmetric flat
coloring $\theta$. Continuity of the finitely many numbered lifts gives
disjoint clopen neighborhoods $E_i$ of $e_i$ in $W$ on which
\eqref{eq:theta} holds.
\end{proof}

\section{Choosing the deletion and the levels}\label{sec:levels}

Keep the notation of Lemma~\ref{lem:three}. For a nonempty clopen
$U\subseteq E_0$ let $D_U$ be obtained from $D$ by deleting
\emph{only} the edges $d_1(e)$ for $e\in U$. We need two facts. First,
the remaining graph admits a coloring with a fixed number of colors
that also records $\theta$. Second, we can choose $U$ to accommodate
any prescribed finite sequence of changes of level. The first fact
will determine how long a sequence to use in the second.

\begin{lemma}\label{lem:refine}
There is a positive integer $N$, independent of $U$, such that $D_U$
admits a separating coloring $c$ with palette $\{1,\ldots,N\}$ for
which the unordered pair $\{c(x),c(y)\}$ determines $\theta(x,y)$
whenever $x,y$ are distinct vertices in the same fiber.
\end{lemma}

\begin{proof}
Let $m$ be a bound on the vertex fibers of $D$, given by the finite
labels. The subgraph $D_U$ is proper, so it has a separating coloring.
By Lemma~\ref{lem:bound} we may take a separating coloring $c_0$ with
palette $\{1,\ldots,q\}$, where $q=B_m$ is independent of $U$.

Fix two primary colors $a<b$. On the clopen set of vertices with these
colors we first choose a continuous function $f$ into $\F_3$ such that
\begin{equation}\label{eq:record}
          f(x)-f(y)=\theta(x,y)
          \quad\text{if }\pi(x)=\pi(y),\
                  c_0(x)=a,\ c_0(y)=b .
\end{equation}
Indeed, the indicated pairs form a compact space mapping injectively to
the first coordinate, by separation. On the image set
$f(x)=\theta(x,y)$, which is continuous, and put $f=0$ on the entire
$b$-class. Extend continuously to the remaining vertices of color $a$.

Consider all retained edges of these two colors, where the color of a
retained edge is the common primary color of its endpoints. Above any
base edge there is at most one such lift of each color. If both occur,
write $d$ for the $a$-lift and $d'$ for the $b$-lift. Flatness of
$\theta$ gives
\[
      f(d^+)-f(d'^+)=\theta(d^+,d'^+)
       =\theta(d^-,d'^-)=f(d^-)-f(d'^-).
\]
Hence $f$ has the same increment on the two lifts. Its increments
descend to a continuous function on their compact edge image in $C$.
Extend to $E(C)$ and take an $\F_3$-potential $h$. Then
$f_{ab}=f-h\circ\pi$ is flat on the retained edges of the two colors
and still satisfies \eqref{eq:record}.

Record at a vertex its primary color and its $q-1$ values $f_{ab}$,
one for each other primary color, in increasing order of that other
color. The result is flat on $D_U$ and separating. From two such records
in a common fiber we can subtract the matching coordinates in increasing
primary color order to recover $\theta$, using its symmetry. This gives
$N=q\,3^{q-1}$.
\end{proof}

\subsection*{Controlling which lifts can change}
Fix $e_*\in E_0$ and put $x_p=d_p(e_*)^-$ for $1\leq p\leq r$.
The vertices $x_p$ are in distinct $\sim$-classes. Let $R_*$ be the
union of the classes of $x_2,\ldots,x_r$, so $x_1\notin R_*$.

\begin{lemma}\label{lem:zero}
If $x,y\in R_*$ are distinct and $\pi(x)=\pi(y)$, then
$\theta(x,y)=0$.
\end{lemma}

\begin{proof}
Choose proper connected subgraphs $R,S$ containing $x,x_p$ and
$y,x_q$, respectively, with $p,q\geq 2$. Since $\pi$ is injective on
each $\sim$-class, $p\neq q$ and $R,S$ are disjoint. Their projections
to $C$ are isomorphisms onto their images. The intersection
$\pi(R)\cap\pi(S)$ contains both $e_*^-$ and $\pi(x)$. It is connected
by Lemma~\ref{lem:intersect}. Pairing the two inverse maps on this
intersection gives a graph map to $\Pairs{D}$, since the two subgraphs
are disjoint. Its image contains $(x_p,x_q)$ and $(x,y)$. Thus
$\theta(x,y)=\theta(x_p,x_q)=0$ by flatness and \eqref{eq:theta}.
\end{proof}

To separate $x_1$ from the other $x_p$ continuously, we will give
$x_1$ level zero and the other $x_p$ a common top level. We need the
conclusion of Lemma~\ref{lem:zero} for the set of vertices of positive
level. This is why we first work with compact subsets of $R_*$ and
only then enlarge them to clopen sets.

\begin{lemma}[Levels]\label{lem:levels}
Given any word $t_1\ldots t_s$ of positive length in $\{1,2\}$, there
are a clopen neighborhood $U\subseteq E_0$ of $e_*$ and a continuous
function $\lambda\colon V(D)\to\{0,\ldots,s\}$ with the following
properties.
\begin{enumerate}
\item For each $e\in U$, both ends of $d_1(e)$ have level $0$, and both
ends of every other lift have level $s$.
\item If a lift of an edge $e$ changes level, then for some
$1\leq j\leq s$ it is $d_1(e)$ with $e\in E_{t_j}$, and its two levels
are $j-1$ and $j$ in some order. Every other lift of $e$ has level $0$
at both ends.
\end{enumerate}
\end{lemma}

\begin{proof}
For $i=1,2$ let $D^{(i)}$ be $D$ with the first lift of every edge in
$E_i$ deleted. For $K\subseteq V(D)$ write $\Sat_i(K)$ for the union of
the vertex sets of the components of $D^{(i)}$ meeting $K$. Let
$\Adj(K)$ consist of $K$ and all vertices joined to $K$ by one edge of
$D$ in either direction. Both operations preserve compactness.
Indeed, saturation is the inverse image of the image under the
component map, and the neighbor sets are images of closed sets of
edges when $K$ is compact. Both operations also take subsets of $R_*$
to subsets of $R_*$. Each component of a deletion is a proper connected
subgraph of $D$, and the same is true of a single edge with its ends.

\smallskip
\noindent\emph{Work backwards from the top level.}
Starting with $K_{s+1}=\{x_2,\ldots,x_r\}$, define
\[
                  K_j=\Sat_{t_j}\bigl(\Adj(K_{j+1})\bigr)
                       \qquad (j=s,s-1,\ldots,1).
\]
These compact sets lie in $R_*$ and are nested, with
$\Adj(K_{j+1})\subseteq K_j$. In particular $x_1\notin K_1$.

\smallskip
\noindent\emph{Enlarge in forward order.}
A compact set $K$ saturated for one of the deletions has arbitrarily
small clopen neighborhoods saturated for that deletion. In fact, for
an open set $O\supseteq K$, the component images of $K$ and
$V(D)\setminus O$ are disjoint compact sets. Separate them by a clopen
set in the component space and pull it back.

By Lemma~\ref{lem:zero}, the compact set
\[
             \{(x,y)\in V(\Pairs{D}):\theta(x,y)\neq 0\}
\]
is disjoint from $K_1\times K_1$. There is an open neighborhood $O$ of
$K_1$ missing $x_1$ whose square is still disjoint from this set.
Indeed, cover the forbidden set by finitely many open rectangles each
of which has one coordinate with closure disjoint from $K_1$, and
exclude those closures. Choose a clopen $M_1$ saturated for
$D^{(t_1)}$ with $K_1\subseteq M_1\subseteq O$.

For $2\leq j\leq s$ choose a clopen $M_j$ saturated for $D^{(t_j)}$
such that
\begin{equation}\label{eq:buffer}
       K_j\subseteq M_j\subseteq
              V(D)\setminus\Adj\bigl(V(D)\setminus M_{j-1}\bigr).
\end{equation}
The right hand side is open and contains $K_j$ because adjacency is
symmetric and $\Adj(K_j)\subseteq K_{j-1}\subseteq M_{j-1}$.
Thus $M_j\subseteq M_{j-1}$ and every neighbor of $M_j$ is in $M_{j-1}$.

\smallskip
\noindent\emph{Read off the levels.}
Let $\lambda(x)$ count the sets $M_j$ containing $x$. It is continuous
and $\{\lambda\geq j\}=M_j$. By \eqref{eq:buffer} levels on an edge
differ by at most one. An edge crossing the boundary of $M_j$ must be
absent from $D^{(t_j)}$ by saturation. It is therefore the first lift
of an edge $e\in E_{t_j}$. Every other lift of $e$ has constant level.
If that level were positive, then at the end where the crossing lift
has positive level we would have two distinct vertices of $M_1$ in a
common fiber with $\theta$-value $t_j\neq 0$. This contradicts the
choice of $M_1$.

The prescribed initial levels at $e_*$ hold because $x_1\notin M_1$
and $x_2,\ldots,x_r\in M_s$. No lift over $E_0$ can change level.
Continuity of the numbered lifts and of $\lambda$ now gives the desired
clopen neighborhood $U$ of $e_*$.
\end{proof}

\section{Restoring all the edges}\label{sec:restore}

Suppose a finite group $G$ of odd order acts on a finite set $Z$. To
contradict connectedness of $D$ it suffices to find a continuous
$w\colon V(D)\to Z$ taking different values at two vertices in the same
fiber, with the following property. For each $e\in E(C)$ there is a
\emph{single} $a(e)\in G$ satisfying
\begin{equation}\label{eq:transport}
         w(d^+)=a(e)\cdot w(d^-)
              \qquad\text{for every lift }d\text{ of }e .
\end{equation}
Indeed, the selection argument of Section~\ref{sec:compact} supplies
continuous choices of $a(e)$, since for fixed $a(e)$ the violating
lifts form a closed set. Taking a potential $\beta$ on $C$ makes
\begin{equation}\label{eq:corrected}
               x\longmapsto \beta(\pi(x))^{-1}\cdot w(x)
\end{equation}
flat on $D$ by \eqref{eq:potential}. The two values remain distinct
because the same permutation acts on the whole fiber.

We will assign a marked point of $Z$ to each color and move it to one
common point as the level increases. At any one step we must be able
to fix the marks carried by other lifts.

\begin{lemma}\label{lem:action}
For every $N\geq 1$ there is an action of a finite group $G$ of odd
order on a finite set $Z$ with distinct points $o,z_1,\ldots,z_N$
and an integer $b\geq 1$ such that
\begin{enumerate}
\item for any $i,i'$ some element fixes $o$ and takes $z_i$ to $z_{i'}$,
\item each $z_i$ can be taken to $o$ in at most $b$ steps, each step
being an element of $G$ fixing all but at most one of the original
marks $z_1,\ldots,z_N$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $Y=\F_3^N$, $Z=\F_7^Y$ and let $o$ be the zero word. Put
\[
                 z_i(y)=
                 \begin{cases}
                    1 & \text{if } y_i=0,\\
                    2 & \text{if } y_i\neq 0.
                 \end{cases}
\]
The marks are nonzero and distinct, as one sees by testing the unit
vectors of $Y$. Allow translations of the index set $Y$ and, independently
at each index, the affine permutations
\[
             u\longmapsto a u+d,\qquad
             a\in\{1,2,4\},\quad d\in\F_7 .
\]
The multipliers form a group of order three. The index translations
normalize the product of the affine groups, so together these
permutations generate a group $G$ of odd order
$3^N\,21^{|Y|}$. Coordinatewise multiplication by $z_{i'}/z_i$
fixes $o$ and takes $z_i$ to $z_{i'}$, since $2^{-1}=4$ in $\F_7$.

Let $H$ be the subgroup generated by the allowed single steps in the
second assertion. Translating the indices along the $i$th axis fixes
all marks except possibly $z_i$, so all index translations lie in $H$.
At the zero index all marks have value $1$, and at the all-ones index
they all have value $2$. Thus $H$ contains the permutation acting by
$u\mapsto 2u-1$ at the zero index alone, and the one acting by
$u\mapsto 2u-2$ at the all-ones index alone. Conjugating by index
translations puts both permutations at any chosen index. At that index
the first composed with the inverse of the second acts by
$u\mapsto u+1$.

Consequently $H$ contains every translation of the additive group of
$Z$. In particular it can take any $z_i$ to $o$. The allowed single
steps are closed under inverses, so choose a finite sequence of them
for each $i$ and take $b$ to be a common length bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Continue under the assumption that $D$ exists. First take the palette
size $N$ in Lemma~\ref{lem:refine}. Next take $G$, $Z$ and $b$ in
Lemma~\ref{lem:action}. Apply Lemma~\ref{lem:levels} to the word
\[
               t_1\ldots t_s=(1,2)^b,\qquad s=2b .
\]
Only now, with $U$ and $\lambda$ fixed, choose the coloring $c$ of
$D_U$ given by Lemma~\ref{lem:refine}. All vertices of $D$ have a color.

For $i\in\{1,\ldots,N\}$ and $t=1,2$, let $S_{it}$ be the set of
colors appearing on the other lifts of edges in $E_t$ whose first lift
has color $i$. More explicitly,
\[
 S_{it}=\{c(d_p(e)^-): e\in E_t,\ c(d_1(e)^-)=i,\ 2\leq p\leq r\}.
\]
These lifts are all retained, so the same colors occur at the terminal
ends. By \eqref{eq:theta} and Lemma~\ref{lem:refine},
\begin{equation}\label{eq:disjoint}
                         S_{i1}\cap S_{i2}=\varnothing .
\end{equation}
Indeed, a common color $h$ would make the same color pair $\{i,h\}$
determine both values $1$ and $2$ of $\theta$.

For each $i$ fix a sequence of $b$ steps from $z_i$ to $o$, padding
with identities if necessary. Replace its $k$th step by two successive
steps, in positions $2k-1,2k$. Use the given step in one of those
positions and the identity in the other. Since the step moves at most
one original mark, \eqref{eq:disjoint} lets us put it in a position $j$
where it fixes every $z_h$ for $h\in S_{i,t_j}$. Writing $g_{i,j}$ for
the resulting steps, put
\[
         z_{i,0}=z_i,\qquad z_{i,j}=g_{i,j}\cdot z_{i,j-1}.
\]
We have $z_{i,s}=o$, and $g_{i,j}$ fixes $z_h$ for every $h\in S_{i,t_j}$.

Now define
\[
                        w(x)=z_{c(x),\lambda(x)}.
\]
This is continuous. To verify \eqref{eq:transport}, fix a base edge $e$.
\begin{enumerate}
\item If $e\in U$, the first lift has level zero at both ends. Its
values are two original marks, possibly equal. All other lifts have
level $s$ at both ends, hence value $o$. Use the first assertion of
Lemma~\ref{lem:action}.
\item If a lift changes level, it is the first lift over an edge of
$E_{t_j}$, crossing between levels $j-1$ and $j$. Its color $i$ is
unchanged. Use $g_{i,j}$ for an upward crossing and $g_{i,j}^{-1}$ for
a downward one. By Lemma~\ref{lem:levels} all other lifts have level
zero at both ends. Their values are marks $z_h$ with $h\in S_{i,t_j}$,
fixed by the chosen element.
\item In all remaining cases both color and level agree at the ends
of every lift. The identity works.
\end{enumerate}
The initial vertices $x_1,x_2$ over $e_*$ have respective values
$z_{c(x_1)}$ and $o$. They are distinct. Formula \eqref{eq:corrected}
therefore gives a nonconstant flat coloring of $D$, a contradiction.
This proves the lifting theorem and completes the proof of
Theorem~\ref{thm:main}.
\end{proof}

\section{Consequences}\label{sec:consequences}

\subsection{Partial permutations and the pro-odd topology}

A partial permutation of a set is a bijection between two of its
subsets. A word in partial permutations and their inverses acts where
all the successive applications are defined. We use the usual convention
for composition of functions, with the rightmost factor acting first.

\begin{corollary}[Odd extensions]\label{cor:odd}
Let $X$ be finite and let $p_1,\ldots,p_d$ be partial permutations of
$X$. They extend to permutations of one finite set $Y\supseteq X$
generating a group of odd order if and only if no word in the $p_i$
and their inverses interchanges two distinct points of $X$.
\end{corollary}

\begin{proof}
Necessity follows because a permutation with a two-cycle has even
order. For sufficiency, use the reduction of Etedadialiabadi and Gao
\cite[Theorem~3.10]{EG}. On the ordered pairs of distinct points of $X$
take the equivalence relation generated by
\[
                (x,y)\longmapsto(p_i(x),p_i(y))
                 \qquad (x,y\in\dom p_i).
\]
Reversal permutes the classes and fixes none by hypothesis. Choosing
one class from each pair of reverse classes defines a tournament on
$X$ for which all the $p_i$ are partial automorphisms. Apply
Theorem~\ref{thm:main}. The chosen extensions generate a subgroup of
the automorphism group of a finite tournament, so have the required
property.
\end{proof}

The following is the free group formulation of Herwig and Lascar
\cite[Section~6]{HL}. The pro-odd topology of a group has as a
neighborhood base at the identity the normal subgroups of finite odd
index.

\begin{corollary}\label{cor:oddclosed}
Let $F$ be a finitely generated free group and $H$ a finitely generated
subgroup. Then $H$ is closed in the pro-odd topology of $F$ if and only
if
\[
                       a^2\in H\ \Longrightarrow\ a\in H
                             \qquad (a\in F).
\]
\end{corollary}

\begin{proof}
In any finite quotient of odd order the image of $a$ is a power of the
image of $a^2$. This gives necessity, since a closed subgroup is the
intersection of the inverse images of its images in these quotients.

Conversely, assume the displayed implication and fix $g\notin H$.
In the action of $F$ on the set $F/H$ of left cosets, no element $w$
can interchange two distinct cosets. Indeed, if $w^2$ fixes $aH$, then
$(a^{-1}wa)^2\in H$, so $w$ already fixes $aH$.

Choose a free basis of $F$ and words in that basis and its inverses
representing $g$ and a finite generating set of $H$. Starting at the
coset $H$, follow each word from right to left and let $X$ consist of
all cosets visited, including $H$. Restrict each basis permutation to
the partial permutation on $X$ defined whenever the image is also in
$X$. A word in these restrictions agrees wherever defined with the
original action. Corollary~\ref{cor:odd} gives extensions to permutations
generating a finite group $Q$ of odd order. Freeness gives a
homomorphism $\varphi\colon F\to Q$.

All the chosen paths, including steps by inverse letters, are preserved.
Thus $\varphi(H)$ fixes the point labeled $H$, whereas $\varphi(g)$
takes it to the different point labeled $gH$. This separates $g$ from
$H$ in a finite quotient of odd order.
\end{proof}

\subsection{The countable random tournament}

Let $M$ be the countable random tournament. It is characterized by the
one-point extension property. Given disjoint finite sets $U,V$ of
vertices, there is a new vertex $z$ with $u\to z$ for $u\in U$ and
$z\to v$ for $v\in V$. Thus for finite tournaments $A\subseteq B$,
any embedding of $A$ in $M$ extends to an embedding of $B$ in $M$, by
adding one vertex at a time. A back-and-forth argument gives
homogeneity, meaning
that each isomorphism between finite subtournaments extends to an
automorphism of $M$.

For example, on the nonnegative integers, for $x<y$ direct $x\to y$
if the bit in position $x$ of $y$ is $1$ (with positions starting at
zero), and direct $y\to x$ otherwise. To realize a prescribed extension
choose a larger integer with the required bits and one additional high
bit set to $1$.

\begin{corollary}\label{cor:ample}
The group $G=\Aut(M)$ with the topology of pointwise convergence has
ample generics. For every $d\geq 1$ the action of $G$ on $G^d$ by
simultaneous conjugation has a comeager orbit. Equivalently, there
is a tuple $(g_1,\ldots,g_d)$ such that
\[
                 \{(h g_1 h^{-1},\ldots,h g_d h^{-1}):h\in G\}
\]
contains a countable intersection of dense open sets in $G^d$.
\end{corollary}

\begin{proof}
Siniora \cite[Proposition~6.3.1]{Siniora} proved the equivalence with
EPPA for finite tournaments. We give the argument for the implication
used here, in the setting of the amalgamation criterion of Kechris and
Rosendal \cite{KR}.

Fix $d\geq 1$. The space $G^d$ is Polish. Indeed, for $M$ discrete the
map $g\mapsto(g,g^{-1})$ identifies $G$ homeomorphically with a closed
subspace of $(M^M)^2$. The inverse equations and preservation of edges
are closed conditions, and prescribing a value of the inverse prescribes
a value of $g$.

A finite system consists of a finite tournament and $d$ specified
automorphisms. An embedding of systems is a tournament embedding
intertwining the specified automorphisms. Two finite systems over a
common subsystem can be amalgamated by taking their disjoint union over
it and directing every edge between the new parts from the first part
to the second. The automorphisms glue because each preserves the common
part and its own complement.

We impose two families of open dense conditions on a tuple
$\boldsymbol{g}=(g_1,\ldots,g_d)\in G^d$.

\smallskip
\noindent\emph{Finite invariant sets.}
For each finite $F\subseteq M$, require some finite set containing $F$
to be invariant under all $g_i$. This is open. Given a nonempty basic
open set, take a finite subtournament containing $F$ and all the domains
and ranges prescribed by the basic conditions. By Theorem~\ref{thm:main}
the partial maps extend simultaneously to automorphisms of a finite
extension. Embed this extension into $M$ over the chosen subtournament
and extend the automorphisms individually to $M$ by homogeneity. This
proves density.

\smallskip
\noindent\emph{Extensions of systems.}
For each finite system on $A\subseteq M$ and each finite extension of
that system, require that if the tuple agrees with the given system on
$A$, the extension embeds in $(M,\boldsymbol{g})$ over $A$. Agreement
on $A$ is clopen and any particular embedding witnesses an open
condition. For density, a basic open set meeting the complement of the
antecedent already meets the requirement. Otherwise incorporate the
prescribed values on $A$ into the basic conditions. As above, extend all
these conditions to a finite system. Amalgamate it with the requested
extension over $A$, embed the amalgam into $M$ fixing the finite set on
which the conditions were imposed, and use homogeneity once more.

There are only countably many requirements, taking extensions up to
isomorphism over their given base. Their intersection is comeager and
dense by the Baire category theorem. Any two tuples in the intersection
are conjugate. Starting with the empty isomorphism of systems, choose on
one side a finite invariant set containing the current domain and the
next vertex. Use the extension condition on the other side to extend
the isomorphism to that set. Alternate the two sides. The union is an
automorphism of $M$ intertwining the tuples, so a single orbit contains
the comeager intersection.
\end{proof}

\noindent\begin{minipage}{\textwidth}
\small
\textsc{School of Mathematical Sciences and School of Pre-university,}\\
\textsc{Dalian Minzu University}\\[0.4em]
\textit{Email address:}\enspace
\href{mailto:wangruijun@dlnu.edu.cn}{\texttt{wangruijun@dlnu.edu.cn}}
\end{minipage}
\end{document}